\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,bm,booktabs,tabularx}

\usepackage[numbers]{natbib}
\usepackage[hidelinks]{hyperref}

\hypersetup{
  pdftitle={Four-dimensional lattice-point bounds for separated moduli and the pairs $(2,3)$ and $(3,5)$},
  pdfauthor={Yiheng Fang}
}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\F}{\mathbb F}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\lcm}{\operatorname{lcm}}

\title{Four-dimensional lattice-point bounds for separated moduli and the pairs $(2,3)$ and $(3,5)$}
\author{Yiheng Fang\\[4pt]\small New York University\\[-1pt]\small \texttt{yf2617@nyu.edu}}
\date{November 2026}

\begin{document}
\maketitle

\begin{abstract}
The discrete analogue of Minkowski's second theorem predicts a sharp upper bound for the number of lattice points in a convex body. Let \(q_i=\lfloor 2/\lambda_i\rfloor+1\), where the \(\lambda_i\) are the successive minima of the half-difference body. In dimension four we prove the bound \(q_1q_2q_3q_4\) whenever \(q_3>2q_4\) or \((q_4,q_3)\) is \((2,3)\) or \((3,5)\), with no further restriction on the first two moduli. In the separated range, a width estimate allows one shear to separate all sections of a given height residue. For the pair \((3,5)\), we prove that a family of convex sets in a rank-three lattice whose pairwise difference sets avoid the triple lattice occupies at most \(125\) classes in total modulo the quintuple lattice. Finally, for each fixed upper bound on \(q_4\), we give a finite equivalent formulation by forbidden independent sets in explicit hypergraphs with edges of size at most five.
\end{abstract}

\vspace{4pt}
{\small
\noindent\textbf{Keywords:} Successive minima, lattice points, convex bodies, residue classes\\[2pt]
\noindent\textbf{MSC 2020:} Primary 11H06, 52C07; Secondary 52C05
}

\section{Introduction}

Successive minima describe the scales at which a convex body acquires independent lattice directions. Minkowski's second theorem uses these scales to bound volume. For lattice-point counts, the sharp conjectural bound rounds each scale individually. Betke, Henk, and Wills \cite[Conjecture~2.1]{bhw} formulated this conjecture for symmetric bodies, and Malikiosis \cite[\S1]{mal} extended it to arbitrary convex bodies by taking minima of the half-difference body.

Let \(K\subset\R^4\) be compact and convex with nonempty interior, and let \(\Lambda\) be a full-rank lattice. Put \(B=K-K\), let \(\lambda_i\) be the successive minima of \(B/2\) with respect to \(\Lambda\), and write
\[
 \beta_i=2/\lambda_i,\qquad q_i=\lfloor\beta_i\rfloor+1,
 \qquad r=q_4,\quad s=q_3 .
\]
Thus \(1/\beta_i\) is the \(i\)-th successive minimum of \(B\). We call the integers \(q_i\) moduli.

\begin{theorem}\label{thm:main}
If \(s>2r\) or \((r,s)\in\{(2,3),(3,5)\}\), then
\begin{equation}\label{eq:product}
 \#(K\cap\Lambda)\le q_1q_2sr .
\end{equation}
Consequently, the bound holds throughout \(s\ge 2r\) and throughout \(r\le 2\).
\end{theorem}

Malikiosis \cite[Corollary~4.1.1]{mal} proved the bound in dimension three and, in dimension four, when \(r\mid s\). This supplies the divisibility cases in the last sentence of Theorem~\ref{thm:main}. General estimates include Tointon's asymptotically sharp bound \cite{tointon} and the volume-sensitive inequality of Wang and Xue \cite{wangxue}.

For integers \(b_1\ge\cdots\ge b_4\ge1\), the difference body of \(\prod_i[0,b_i]\) contains the first \(i\) coordinate vectors at scale \(1/b_i\), and any smaller dilate forces coordinates \(i,\dots,4\) of each integer point to vanish. Thus \(\beta_i=b_i\), and the box attains equality with \(\prod_i(b_i+1)\) points. See Bey, Henk, Henze, and Linke \cite[Theorem~1.2]{bhhl} for the corresponding lattice-parallelepiped bound. As a nonbox example, take the hull of all vertices of \([0,4]^3\times[0,2]\) except \((4,4,4,2)\). The origin and all axis endpoints remain, so the same minima calculation gives \((r,s)=(3,5)\). Here \(r\nmid s\) and the direct projection estimate of Section~\ref{subsec:projection} gives \(C_2=C_3=8\ge q_2=q_3=5\).

For a lattice \(L\) and a compact convex set \(P\) in its span, write \(N_j(P;L)\) for the number of classes of \(L/jL\) represented by \(P\cap L\). A key result is the following bound on the sum of the residue counts of a family.

\begin{theorem}\label{thm:family}
Let \(L\) be a rank-three lattice and let \(\mathcal P\) be a finite indexed family of compact convex sets in its real span, each meeting \(L\). If \((P-Q)\cap3L=\varnothing\) for distinct members, then
\[
 \sum_{P\in\mathcal P}N_5(P;L)\le125 .
\]
Here \(P-Q\) is the set of differences of all real points of the two sets.
\end{theorem}

Our starting point is Malikiosis's successive-minimum flag. The sections with the same height residue are disjoint modulo the fourth modulus, even at the level of real differences. Xue's residue monotonicity in ranks one and two \cite[Theorem~1.1]{xue} reduces the lattice-point bound to a rank-three count modulo the third modulus. When \(s>2r\), a width estimate controls every gap between heights in the same residue, and one shear gives the required separation. For \((r,s)=(3,5)\), the residue classes of a tripled empty tetrahedron constrain what the other sections can occupy. This yields Theorem~\ref{thm:family}.

The same flag gives cutoffs on \(q_1,q_2\) and a finite equivalence for every fixed cap on \(q_4\) (Theorem~\ref{thm:finite}). The general four-dimensional conjecture remains open. At \(q_4=3\) the first unresolved tuple is \((q_1,q_2,q_3,q_4)=(4,4,4,3)\).

\section{The flag and section separation}\label{sec:shear}

Choose independent \(v_i\in\Lambda\) with \(\beta_i v_i\in B\), extending the preceding vectors in order. The minima are attained since any bounded dilate contains finitely many lattice points and some dilate contains a lattice basis. Write \(V_j=\Span_{\R}(v_1,\ldots,v_j)\), with \(V_0=\{0\}\). For \(a>\beta_i\) let \(j\) be the number of indices with \(\beta_\ell\ge a\). The first \(j\) vectors belong to \(B/a\) and span its lattice points by the definition of the next minimum. Since \(j<i\), we have
\begin{equation}\label{eq:flag}
 B\cap a\Lambda\subset V_{i-1}\qquad(a>\beta_i).
\end{equation}
In particular \(v_1\) is primitive, for a proper lattice divisor of \(v_1\) would contradict \eqref{eq:flag} at \(i=1\).

For a subgroup \(H\le L\), let \(D(P;H)\) count the cosets of \(H\) represented by \(P\cap L\). Suppose a rank-three lattice \(L\) has a flag \(U_j\) of lattice-spanned \(j\)-planes, and integers \(d_1\ge d_2\ge d_3\ge1\) satisfy \((P-P)\cap d_jL\subset U_{j-1}\) for \(1\le j\le3\). Put \(L_j=L\cap U_j\). Then
\[
 D(P;d_jL_j)=D(P;d_jL_{j-1}).
\]
Starting from injectivity modulo \(d_1L_1\), apply Xue's monotonicity at rank one to \(d_1,d_2\), and at rank two to \(d_2,d_3\), using the equalities at each change of subgroup. This gives
\begin{equation}\label{eq:rankcount}
 \#(P\cap L)\le \frac{d_1d_2}{d_3^2} N_{d_3}(P;L)
 \le d_1d_2d_3 .
\end{equation}
It applies to compact convex \(P\) in every affine dimension.

Set \(M=\Lambda\cap V_3\). Choose a linear form \(f\) with kernel \(V_3\) and \(f(\Lambda)=\Z\), by making a rational normal primitive in lattice coordinates. Fix \(e\in\Lambda\) with \(f(e)=1\). For each occupied height \(h\in f(K\cap\Lambda)\), put \(P_h=(K\cap f^{-1}(h))-he\). For distinct \(h,h'\) congruent modulo \(r\),
\begin{equation}\label{eq:real}
 (P_h-P_{h'})\cap rM=\varnothing .
\end{equation}
Indeed, a point in this intersection would lift by \((h-h')e\) to a point of \(B\cap r\Lambda\) outside \(V_3\). Thus for each height residue \(\sum_h N_r(P_h;M)\le r^3\). Applying \eqref{eq:rankcount} with \((d_1,d_2,d_3)=(q_1,q_2,s)\) within each section shows that \(\sum_h N_s(P_h;M)\le s^3\) in each height residue implies \eqref{eq:product}.

We give the simultaneous translation used in the separated range. Put \(A_t=(B\cap f^{-1}(t))-te\). If \(A_r\) is empty there are no positive height gaps divisible by \(r\), since \(0\in B\). Otherwise \(A_r\cap rM=\varnothing\) by \eqref{eq:flag}. For a compact convex set \(A\) avoiding a nonempty subset \(T\) of a lattice, a point \(v\in T\) minimizing \(\#(\conv(A\cup\{v\})\cap T)\) is the only point of \(T\) in its enlarged hull. Indeed, using a second point on a segment from \(v\) to \(A\) gives a smaller hull omitting \(v\), since expressing \(v\) in that hull would put \(v\) in \(A\). Use this observation with \(A=A_r\) and \(T=rM\). Then
\[
 A_r\cap(v+tM)=\varnothing\qquad(t\ge r,\ t\in\R).
\]
A point \(v+tu\in A_r\) for \(u\in M\setminus\{0\}\) would give the second point \(v+ru\) on its segment to \(v\). In the height residue \(a\) translate \(P_h\) by \(-((h-a)/r)v\). If \(h-h'=kr>0\), then \(P_h-P_{h'}\subset A_{kr}\) and \(A_{kr}/k\subset A_r\). A collision modulo \(sM\) after translation would give a point of \(A_r\) in \(v+(s/k)M\). This is impossible if \(kr\le s\).

Let \(w=\max_B f\), \(m=\lfloor s/r\rfloor\), and \(W=\sum_{i=1}^3 1/\beta_i\). If \(w\ge(m+1)r\) and \(m\ge1\), take a point \(u=w(e+\sum_{i=1}^3\alpha_i v_i)\in B\) at height \(w\). The set
\[
 E=\left\{\sum_{i=1}^3 z_iv_i:\sum_{i=1}^3 |z_i|/\beta_i\le1\right\}
\]
lies in \(B\cap V_3\), so \((kr/w)u+(1-kr/w)E\subset B\) for \(k=1,2\). Write \(\delta(x)=\operatorname{dist}(x,\Z)\). Independently rounding the \(k\alpha_i\) would produce a point of \(r\Lambda\) at height \(kr\) if \(\sum_i\delta(k\alpha_i)/\beta_i\le1/r-k/w\). This contradicts \eqref{eq:flag}, so both inequalities are strict in the opposite direction. For \(0\le d=\delta(x)\le1/2\) we have \(\delta(2x)\le 1-2d\). Summing twice the first inequality and once the second gives
\begin{equation}\label{eq:width}
 rW>3-4r/w .
\end{equation}
If \(s>2r\), then \(\beta_i\ge2r\) for \(i\le3\), so \(rW\le3/2\), whereas \(w\ge(m+1)r\ge3r\) would force \(rW>5/3\). Hence \(w<(m+1)r\), and every same-residue height gap is at most \(mr\le s\). The translations give disjoint occupied classes modulo \(sM\), proving this part of Theorem~\ref{thm:main}.

\section{Residue estimates for close moduli}\label{sec:residues}

For each occupied class modulo \(sL\) in a compact convex set \(P\), choose the point minimizing a linear form with distinct values on \(P\cap L\). The representatives are distinct modulo every \(kL\) with \(k\ge s\). Indeed, if \(y-x=ku\ne0\) with \(y\) the larger point, then \(y-su\in[x,y]\cap L\) is smaller in the class of \(y\) modulo \(sL\). For \(r<s<2r\), let \(d_\xi\) be the affine dimension of the fibre \((P\cap L)\cap\xi\) in an occupied class \(\xi\bmod rL\). With \(x\) a point of that fibre and \(H\) the lattice induced by \(L\) on the span of its differences, the representatives \(y\) in it yield distinct values of \((y-x)/r\bmod2H\). Thus
\begin{equation}\label{eq:reps}
 N_s(P;L)\le\sum_\xi 2^{d_\xi}.
\end{equation}
This argument applies in any rank.

We also use a change of lattice. Translate \(P\) to put one of its lattice points at zero, let \(J\) be the subgroup generated by the translated lattice points, and restrict \(P\) to the span of \(J\). The point set stays the same. The occupied classes modulo \(rJ\) and \(rL\) are in bijection because \(x\equiv y\bmod rL\) implies \(x+(y-x)/r\in P\cap L\), hence \((y-x)/r\in J\). At any modulus, passing from \(L\) to \(J\) can only increase the count.

\begin{lemma}\label{lem:missing}
In rank three, write \(m_j=j^3-N_j(P;L)\). If \(m_r\ge1\), then \(m_s\ge m_r+3\) for \((r,s)=(2,3)\), and \(m_s\ge m_r+8\) for \((r,s)=(3,5)\).
\end{lemma}

\begin{proof}
The empty case is immediate. Apply the minimum-hull observation in Section~\ref{sec:shear} with \(T\) the union of the missing classes modulo \(rL\). Repeat \(m_r-1\) times, removing each newly occupied class from \(T\). The resulting hull \(P'\) misses exactly one class \(u+rL\). Place \((P'-u)/r\) in the interior of a maximal lattice-free closed convex set \(C\), where lattice-free means that its interior avoids \(L\). First add a ball of radius smaller than the distance to \(L\). The closure of the union of a chain of extensions is lattice-free: a simplex surrounding an interior lattice point of the closure could have its vertices approximated by points of one chain member, making that lattice point interior to the member. Thus Zorn's lemma gives a maximal extension. By Lov\'asz's theorem \cite[Theorem~1]{averkov}, it is a polyhedron with rational linear recession space and a lattice point in the relative interior of each facet.

Let \(O=u+r\operatorname{int}C\). Repeat the \(m_r-1\) additions from \(P\), choosing within \(O\) and leaving \(u+rL\) out of \(T\). The choices exist since \(P'\subset O\). Each chosen \(v\) gives a fresh class modulo \(sL\). If \(v+sw\), with \(w\in L\setminus\{0\}\), were in the previous hull, then \(v+rw\) would be a second point of the current \(T\) in the new hull. Write \(k=s-r\). For each \(z\in kC\cap L\), the class \(u-z+sL\) misses all of \(O\), since a point \(p\in O\) in that class would give the interior lattice point
\[
 \frac{p-u+z}{s}=\frac rs\frac{p-u}{r}+\frac ks\frac zk
 \in\operatorname{int}C\cap L.
\]
We show that \(C\) supplies four classes modulo three and \(2C\) nine classes modulo five.

If \(C\) is unbounded, let \(v\in L\) be primitive in its nonzero recession space. There are at least two facets, since a half-space has a nonlinear recession cone and the whole space is not lattice-free. Choose lattice points \(a,b\) in the relative interiors of two distinct facets. The lines \(a+\R v,b+\R v\) stay in the respective facet interiors. Lattice points on distinct lines cannot coincide modulo \(jL\) for \(j\ge2\), since their convex combination with weights \((j-1)/j,1/j\) would be an interior lattice point. Take \(a,a+v,a+2v,b\) modulo three. Modulo five take \(2a,a+b,2b\) with \(iv\), \(i=0,1,2\), added to each. A coincidence between rows would give a coincidence of the two facet lines modulo five, since \(2\) is invertible modulo five, and within each row primitivity gives distinct classes.

If \(C\) is bounded, it has at least four facets, as at most three normals either have a common kernel or are all negative on some direction. Take relative-interior lattice points of four different facets. Their four classes modulo three are distinct by the same interior combination argument. Any convex combination involving at least two of them with positive weights is interior to \(C\). Therefore their hull has just those four lattice points, all vertices. If it is planar, triangulate on a diagonal. An empty lattice triangle is unimodular in the induced lattice, since a nonzero class of its edge lattice would have a representative in the fundamental parallelogram and, by reflection if needed, in the triangle. In coordinates with diagonal endpoints \((0,0),(1,0)\), the other vertices are \((b,1),(c,-1)\). Their diagonal crosses the first in its interior, giving \(0<b+c<2\) and hence \(b+c=1\). Doubling this unimodular parallelogram yields nine classes modulo five, since the induced lattice is saturated.

Otherwise the hull is an empty tetrahedron. By White \cite[Theorem~1 and the following remark]{white}, two opposite edges lie at heights zero and one of a primitive integral form. The doubled tetrahedron has two doubled edges at heights zero and two, each giving three classes by primitivity. Its central section is a lattice translate of a parallelogram with edges \((1,0),(p,d)\) in horizontal lattice coordinates, where \(d>0\). When \(5\nmid d\) the four corners are distinct modulo five. When \(5\mid d\) the rows of second coordinate \(0,1,2\) give at least \(2,1,1\) classes, since their horizontal intervals have length one. The three heights are distinct modulo five, giving at least ten classes in this case.
\end{proof}

For \((r,s)=(2,3)\), put \(t=N_2(P;L)\). In an occupied parity class \(a\), let \(U\) be the set of normalized representatives \((y-x)/2\bmod2L\) for a fixed lattice point \(x\) of the fibre. Taking midpoints gives the occupied parities \(a+U+U\). Three elements of \(U\) force a parity plane, and five force the whole space, since any two subsets of size five of the eight-element group intersect. For \(t=1\) two representatives in a fibre are impossible. For \(2\le t\le3\) each fibre has at most two representatives. For \(t=4\) pass to \(J\) as above: in rank three the occupied classes in \(J/2J\) are zero and a basis, so contain no plane, giving at most eight representatives. In rank at most two Xue gives \(N_3(P;J)\le (3/2)^2t=9\). For \(t=5\) there are at most four representatives per fibre. Lemma~\ref{lem:missing} bounds \(t=6,7\). In order from \(t=0\) to \(8\), the bounds are
\[
 0,\ 1,\ 4,\ 6,\ 9,\ 20,\ 22,\ 23,\ 27.
\]
In a height residue the \(t\)'s sum to at most eight. If every \(t\le4\), the sum of the bounds is at most \(18\) by the ratio \(9/4\). If the largest \(t\) is \(5,6,7,8\), the corresponding bounds on the sum are \(26,26,24,27\). This gives \(s^3\) and proves the \((2,3)\) case of Theorem~\ref{thm:main}.

\section{The section-family bound at moduli three and five}\label{sec:family}

If a fibre modulo \(3L\) has dimension at least two, normalize it by subtracting one of its points and dividing by three. In the triangle on three noncollinear normalized points, take a triangle of minimal positive area on points of the induced lattice. It is empty by subdivision, hence unimodular as in Lemma~\ref{lem:missing}. Its triple, translated back into \(P\), gives eight residues in an affine plane modulo three: of the ten pairs \(i,j\ge0\), \(i+j\le3\), only the three vertices are identified. If the fibre has dimension three, take an empty tetrahedron by minimizing positive volume in the same way. Its triple lies in \(P\) up to lattice translation.

\subsection{Complements of tripled tetrahedra}\label{subsec:patterns}
By White's theorem take the tetrahedron to have coordinates \((0,0),(u,0),(0,1),(w,1)\), with height last and \(u,w\) primitive and independent in the horizontal real plane. Up to an affine bijection of \(L/3L\) with \(F=\F_3^3\), the residues of the tripled tetrahedron contain one of the following \(17\)-element patterns:
\begin{align*}
 S&=\{(x,y,z)\in\{0,1,2\}^3:x+y+z\le3\},\\
 S_\eta&=\{(x,0,z):x,z\in\F_3\}\\
 &\quad{}\cup\{(x,y,z):y,z\in\{1,2\},\ x\in\F_3,\ x\ne\eta_{yz}\},
 \qquad\eta\in\F_3^{2\times2}.
\end{align*}
If \(u,w\) are independent modulo three, the three edges based at zero give a residue basis, and nonnegative integer combinations with sum at most three give \(S\). Otherwise choose a horizontal basis with \(u=(1,0)\) and \(w=(p,d)\), \(3\mid d\) and \(d>0\). The endpoint layers give the line \(y=z=0\). At height one the section is the parallelogram with edges \(2u,w\), so row zero has three first-coordinate residues and rows \(1,2\) have at least two each by their interval lengths of two. At height two use the basis beginning with \(w\), orienting the second coordinate so that \(u\) has positive second coordinate, and the edges \(2w,u\). The change back modulo three preserves the row direction and the zero row and can interchange the other two rows. This gives \(S_\eta\).

In either complement every affine plane meets the complement in at most seven points. In \(F\setminus S\) there are six full affine lines, and every \(j\ge4\) of them form a connected collection under intersection, with a union of size \(j+4\). No collection of at most three covers nine points. In \(F\setminus S_\eta\) the full lines form two components, one in each of \(y=1,2\), each with two intersecting lines and a five-point union. Covering at least nine points requires all four lines. To reproduce these finite assertions, form the distinct sets \(a+\F_3v\) and \(a+\F_3v+\F_3w\), with \(a,v,w\in F\), \(v\ne0\) and \(w\notin\F_3v\) for the planes. This gives \(117\) lines and \(39\) planes. For each of the \(82\) patterns, intersect all planes with its complement, retain the lines contained in the complement, and count the union and connected components of the intersection graph for every subcollection of these lines.

\subsection{A planar grid calculation}\label{subsec:grid}
Suppose the occupied classes of \(Q\bmod3L\) are the five-point union of two intersecting lines, each realized by a progression \(a,a+v,a+2v,a+3v\) in \(Q\) with primitive \(v\in L\). Then \(N_5(Q;L)\le9\). Pass to the generated lattice \(J\). The progressions still give full lines in \(J/3J\), and the two lines intersect there by injectivity on the occupied classes. The five classes contain zero and generate \(J/3J\), so \(J\) has rank at most two. The independent line directions in \(L/3L\) force rank two. A planar fibre would give eight classes, so \eqref{eq:reps} bounds \(N_5(Q;J)\) by ten.

If equality holds, Xue's Lemma~3.1 \cite{xue} gives a lattice-convex subset of exactly ten points, injective modulo \(5J\). It has exactly two in each class modulo three by \eqref{eq:reps} and is two-dimensional since a lattice line has at most five classes modulo five. Xue's Lemma~3.2 puts it in \(\{0,\ldots,7\}^2\) in suitable affine lattice coordinates.

Use the \(54\) patterns obtained by choosing one of nine intersection points in \(\F_3^2\) and an unordered pair of directions from \((1,0),(0,1),(1,1),(1,2)\). Order the five classes by increasing number of unordered pairs of grid points, breaking ties lexicographically by their residues. Starting from the empty selection, append a pair in the next class and form the convex hull of the selected points. Keep the branch if the grid points in the hull have only the allowed residues, at most two per residue, and are injective modulo five. These conditions pass to smaller hulls. Use equality for singleton membership, collinearity and coordinate bounds for a segment, and nonnegative determinants against each directed edge of the counterclockwise hull for a polygon. The numbers of retained branches from depth zero through three are \(54,144,39,0\), excluding any full selection.

\subsection{The joint count}\label{subsec:joint}
First, if \((P-Q)\cap3L=\varnothing\) and \(1\le N_5(Q;L)\le20\), place \((P-Q)/3\) in \(\operatorname{int}C\) as in Lemma~\ref{lem:missing}. The nine classes \(z\bmod5L\) from \(2C\) give nine translates by \(-z\) of the occupied classes of \(Q\) in the complement of those of \(P\), by the same convex-combination argument applied to \(P-Q\). Hence the counts sum to at most \(125\). In case of equality all nine translates equal the complement, so the occupied classes of \(Q\) are invariant under the subgroup generated by the shift differences. This subgroup contains a translate of the nine shifts and therefore has at least \(25\) elements in the vector space \(L/5L\). A nonempty invariant set has at least \(25\) elements, so the two counts sum to at most \(124\).

To prove Theorem~\ref{thm:family}, first suppose no member has a three-dimensional fibre modulo three. Then \eqref{eq:reps} gives a total at most \(4\cdot27=108\) by disjointness of the occupied classes. Otherwise choose a member \(P\) with a three-dimensional fibre. Its residue pattern leaves \(m=27-N_3(P;L)\le10\) classes for the others. If \(m=0\) the bound is immediate. If \(m>0\), Lemma~\ref{lem:missing} gives \(N_5(P;L)\le125-m-8\). Each other member has fibres of dimension at most one, since a planar fibre would give eight points in one affine plane of the complement.

Choose representatives modulo five for the other members and let \(I\) consist of the classes modulo three with two representatives. Their total count is at most \(m+|I|\), which suffices if \(|I|\le8\). For each class of \(I\), the segment joining its representatives contains the first three primitive steps from one end. These progressions give full affine lines whose union covers \(I\). Intersecting lines must belong to the same member of the family.

If \(|I|\ge9\) and the pattern is \(S\), the lines are connected, so one member \(Q\) contains all of them. At most one class is left for other members besides \(P,Q\), and it contributes at most one class modulo five since a doubled class would require a full line. As \(N_5(Q;L)\le2m\le20\), the strict two-set estimate suffices. If the pattern is \(S_\eta\), both five-point components occur. When they belong to one member \(Q\), the same estimate suffices. When they belong to distinct members, each has exactly the five classes of its component and both lines are realized by the progressions. Section~\ref{subsec:grid} bounds their contributions by nine each, while \(m=10\) gives \(N_5(P;L)\le107\). This completes the proof. Applied to \eqref{eq:real} with \(r=3\), the theorem supplies \(s^3\) in each height residue and finishes the proof of Theorem~\ref{thm:main}.

\section{Cutoffs at fixed third and fourth moduli}\label{sec:cutoffs}

Assume \(r<s<2r\). We first show that a counterexample has \(q_2<\lcm(2r,s)\). We give a slightly more general rounding estimate for use at \((r,s)=(3,4)\).

Choose the first three flag vectors to minimize the index of \(S_0=\sum_{i=1}^3\Z v_i\) in \(M\). Here \(V_3\) is fixed, as \(B\cap r\Lambda\) spans it by \eqref{eq:flag} and \(\beta_3\ge r\). Any nonzero class of \(M/S_0\) has centered coordinates \(|c_i|\le1/2\) with \(\sum_i|c_i|>1\). Otherwise, with \(j\) the last nonzero coordinate, \(\beta_j\sum c_i v_i\in E\) since \(\beta_j\le\beta_i\) for \(i\le j\). Replacing \(v_j\) then reduces the index by the determinant factor \(|c_j|\). Thus the closed unit cross-polytope of these coordinates contains only zero and the coordinate vertices from \(M\). The three-dimensional classification recorded in \cite[(3)]{mordell} gives \(M=S_0\) or \(M=S_0+\Z(v_1+v_2+v_3)/2\).

Let \(M_i=\Lambda\cap V_i\) and take \(w_2,w_3\) with \(M_i=M_{i-1}\oplus\Z w_i\), possible since these quotients are torsion-free of rank one. If \(M=S_0\), use \(w_i=v_i\). For integers \(t_1,t_2\) with \(s\mid t_2\), take
\[
 H=t_1M_1+t_2\Z w_2+s\Z w_3,\qquad
 d_i=\frac{2r}{\gcd(2r,t_i)}\ (i=1,2),\qquad d_3=\frac{2r}{\gcd(2r,s)}.
\]
Use either \(t_1=t_2\le q_2\) or \(t_2=q_2,\ t_2\mid t_1,\ t_1\le q_1\), with \(t_1,t_2>0\). In both cases \(H\subset sM\). We claim that \(rW\le5/3\) and \(2rU\le1\) suffice for \eqref{eq:product}, where
\begin{equation}\label{eq:round}
 U=\sum_{i=1}^3\frac{\lfloor d_i/2\rfloor}{d_i\beta_i}
       -\min_{j:\,d_j\ge3}\frac{\mathbf 1_{\{d_j\ \mathrm{even}\}}}{d_j\beta_j}.
\end{equation}
The minimum exists since \(s\) lies strictly between \(r\) and \(2r\), so \(d_3\ge3\).

By \eqref{eq:width}, \(w<3r\), so the only possible positive gaps in a height residue are \(r,2r\). Use the translations of Section~\ref{sec:shear}, now modulo \(H\). They separate at gap \(r\). A collision at gap \(2r\) gives \(2re+x\in B\) with \(x\in 2v+H\). Then \(A_r\) contains \(x/2+E/2\). Put \(x/(2r)=\sum_i\alpha_i v_i\). If \(M=S_0\), each \(\alpha_i\) belongs to \(d_i^{-1}\Z\). At least one \(2\alpha_j\) is nonintegral, by \eqref{eq:flag} at height \(2r\). At that coordinate \(d_j\ge3\), and if \(d_j\) is even the rounding error is at most \(1/2-1/d_j\). The other rounding errors are at most \(\lfloor d_i/2\rfloor/d_i\). Thus the weighted error in rounding to \(S_0\) is at most \(U\). If \([M:S_0]=2\), round all coordinates either to integers or to half-integers. The two distances in each coordinate sum to \(1/2\), so the better total weighted error is at most \(W/4<1/(2r)\). In both cases \(x/2+E/2\) meets \(rM\), a contradiction.

To count a translated section, a difference in \(H\) lies in \(V_2\) by \eqref{eq:flag}. If \(t_1=t_2=t\), then \(H\cap V_2=tM_2\). The rank-one and rank-two monotonicity inequalities, first from \(q_1\) to \(q_2\) and then from \(q_2\) to \(t\), give \(\#(P_h\cap M)\le(q_1q_2/t^2)D(P_h;H)\). If \(t_2=q_2\), then \(H\cap V_2\subset q_2M_2\), so the difference lies in \(V_1\). Now \(H\cap V_1=t_1M_1\), and rank-one monotonicity gives the factor \(q_1/t_1\). Both counts use the same argument as \eqref{eq:rankcount}. The translations preserve individual coset counts, and \([M:H]=t_1t_2s\). Thus each height residue has at most \(q_1q_2s\) lattice points.

For \(q_2\ge t=\lcm(2r,s)\), take \(t_1=t_2=t\). Then \(t\ge4r\), and \(\beta_3\ge r\) gives \(rW\le 1+2r/(4r-1)\le5/3\), since this range requires \(r\ge2\). Also \(d_1=d_2=1\), so \(U\le 1/(2\beta_3)\le 1/(2r)\). This proves the claimed cutoff on \(q_2\).

\subsection{A cutoff from projected fibres}\label{subsec:projection}
Project along the primitive \(v_1\), writing \(\pi\) for the quotient map, \(P=\pi K\), \(L=\pi\Lambda\), and \(U_j=\pi V_{j+1}\). These form a rank-three lattice and its flag. Let \(\ell(y)\) be the length of the fibre over \(y\), in units of \(v_1\), and let \(P_d=\{y\in P:\ell(y)\ge d\}\) for \(d\ge0\). These sets are compact and convex: use pairs of points of \(K\) differing by at least \(dv_1\) along the fibre, and combine both endpoints with the same convex weights. Every fibre contains at most \(q_1\) lattice points, since its length is at most \(\beta_1\).

For \(i\in\{2,3,4\}\), suppose \(a\bar x\in P-P\) with \(a>0\) and \(\bar x\in L\setminus U_{i-2}\). Interpolate a lift of \(a\bar x\) in \(B\) with \([-\beta_1v_1,\beta_1v_1]\) using weight \(b/a\) on the lift, where \(b=2a\beta_1/(2\beta_1+a)\). The resulting interval over \(b\bar x\) has length \(b\), so it meets \(b\Lambda\) outside \(V_{i-1}\). By \eqref{eq:flag} this forces \(b\le\beta_i\), or
\[
 a\le C_i=\frac{2\beta_1\beta_i}{2\beta_1-\beta_i}.
\]
Consequently if \(C_i<q_i\) for all \(i=2,3,4\), applying \eqref{eq:rankcount} to \(P\) and multiplying by the fibre cap \(q_1\) gives \eqref{eq:product}.

Write \(N=q_2sr\), and let \(n_k\) count fibres with at least \(k\) lattice points. Apply \eqref{eq:rankcount} to \(P_{k-1}\) with the three numbers
\begin{equation}\label{eq:levels}
 b_i(k)=
 \begin{cases}
 q_i,&2(k-1)\ge q_i,\\
 \lfloor C_i\rfloor+1,&2(k-1)<q_i
 \end{cases}
 \qquad(i=2,3,4).
\end{equation}
These are nonincreasing with \(i\), since both \(C_i\) and \(q_i\) are nonincreasing, \(C_i\ge\beta_i\), and the first branch is a final segment of indices. In the second branch the projected difference bound supplies the hypothesis. In the first, a difference \(q_i\bar x\) outside \(U_{i-2}\) between two points in \(P_{k-1}\) lifts to an interval of length at least \(2(k-1)\ge q_i\) in \(B\). It meets \(q_i\Lambda\) outside \(V_{i-1}\), which is impossible. Thus \(n_k\le B_k=\prod_{i=2}^4 b_i(k)\).

If \(n_1\le N\), the product follows. Otherwise let \(J\) be the last \(k\) with \(n_k>N\). Then \(J\le m_2=\lceil q_2/2\rceil\), by \eqref{eq:levels}. There is a fibre over \(p\in L\) containing exactly \(J\) lattice points since \(n_J>n_{J+1}\). For \(k\ge q_2+2-J\), we have \(k>J\). Put \(d=k-1\). If \(n_k>0\), the set \(Q=\conv(P_d\cup\{p\})\) contains all \(n_k\) projection points and the additional point \(p\). Suppose a difference \(q_i\bar x\) in \(Q-Q\) violates the projected flag. Its endpoints have the form \((1-u)p+uy,(1-v)p+vz\) with \(y,z\in P_d\), \(0\le v\le u\le1\), after reversing the sign if needed. Here \(u>0\). Dividing the difference by \(u\) gives a projected difference between \(y\) and \((v/u)z+(1-v/u)p\), with fibre lengths at least \(d\) and \(J-1\). Their difference gives an interval in \(B\) of length at least \(d+J-1\ge q_2\) above \((q_i/u)\bar x\). Scale that interval by \(u\) and add \((1-u)[-\beta_1v_1,\beta_1v_1]\). The new interval lies in \(B\) above \(q_i\bar x\) and has length at least \(q_i\), since \(2\beta_1\ge 2(q_2-1)\ge q_2\). It meets \(q_i\Lambda\) outside \(V_{i-1}\), a contradiction. Applying \eqref{eq:rankcount} to \(Q\) gives \(n_k\le N-1\), also true when \(n_k=0\).

With \(b=q_1\) and \(a=q_2\), sum the excesses for \(k\le J\) and the deficits for \(k\ge a+2-J\). This yields
\begin{equation}\label{eq:deficit}
 \#(K\cap\Lambda)\le bN+\sum_{k=1}^{J}(B_k-N)-\max\{0,b-a-1+J\}.
\end{equation}
For \(i=2,3,4\), put
\[
 c_i=\left\lceil\frac{2(b-1)q_i}{2(b-1)-q_i}\right\rceil,
 \qquad m_i=\lceil q_i/2\rceil .
\]
The denominators are positive since \(b\ge a\ge3\). The ratio \(2xy/(2x-y)\) decreases with \(x\) and increases strictly with \(y\), so \(C_i\) is strictly less than the unrounded ratio defining \(c_i\). Replace \(\lfloor C_i\rfloor+1\) by \(c_i\) in \eqref{eq:levels}, and denote the new products by \(B'_k\). Since \(c_2\ge a+1\), we have \(B'_k-N\ge1\) for \(k\le m_2\). Hence \(a+1-J+\sum_{k=1}^J(B'_k-N)\) is maximal at \(J=m_2\). Grouping the three ranges cut out by \(m_4,m_3,m_2\) in this maximum gives
\begin{equation}\label{eq:threshold}
\begin{split}
 G_*(b,a,s,r)={}&a+1-m_2+m_4(c_2 c_3 c_4-N)\\
   &+(m_3-m_4)(c_2 c_3 r-N)+(m_2-m_3)(c_2 sr-N).
\end{split}
\end{equation}
Thus \(b\ge G_*(b,a,s,r)\) suffices in \eqref{eq:deficit}. For fixed \(a,s,r\), the \(c_i\) are nonincreasing in \(b\) and equal \(q_i+1\) once \(b\ge1+a(a+1)/2\), since the unrounded ratio exceeds \(q_i\) by \(q_i^2/(2(b-1)-q_i)\). Thus \(G_*\) is nonincreasing and eventually constant.

At \((r,s)=(3,4)\), the table gives the first \(b\) reaching \(G_*\) and, where smaller, a threshold from \eqref{eq:round}:
\[
\begin{array}{c|r|r|c|r}
 a&\text{first }b\ge G_* & b\text{ from rounding}&(t_1,t_2)&
       \text{counterexample cap}\\ \hline
 4&107&-&-&106\\
 5&135&-&-&134\\
 6&152&-&-&151\\
 7&180&-&-&179\\
 8&197&24&(24,8)&23\\
 9&225&25&(4,4)&24\\
 10&242&19&(4,4)&18\\
 11&270&16&(4,4)&15
\end{array}
\]
The first threshold is checked by evaluating \eqref{eq:threshold} at the displayed integer and its predecessor. For the rounding rows evaluate \(rW,2rU\) at \((\beta_1,\beta_2,\beta_3)=(b-1,a-1,s-1)\). Both quantities are nondecreasing in the reciprocal variables for the displayed \(t_1,t_2\): for \(U\), write the subtraction of the minimum as a maximum of expressions with nonnegative coefficients. Hence the rounding tests apply for all greater \(b\) at the stated \(a\). The caps leave \(598\) pairs \((b,a)\) at \((r,s)=(3,4)\).

\section{A finite equivalence at bounded fourth modulus}\label{sec:finite}

Fix an integer \(R\ge1\). Use tuples with \(3\le r\le R\), \(r<s<2r\), \((r,s)\ne(3,5)\), and
\[
 s\le a=q_2<\lcm(2r,s),\qquad a\le b=q_1<G_*(b,a,s,r).
\]
Use the additional caps from Section~\ref{subsec:projection} when \((r,s)=(3,4)\). The list is finite by eventual constancy of \(G_*\), and every counterexample with \(q_4\le R\) has a tuple on it by Theorem~\ref{thm:main}, the divisibility case, and the cutoffs.

For each tuple let \(U_j=\Span_\R(e_1,\dots,e_j)\) be the coordinate flag. Use the lattice \(L_0=\Z^4\) and the lattices \(L_0=\Z^4+\Z a_0/n\), where \(a_0\) is any signed permutation of a row in the following table:
\begin{equation}\label{eq:lattices}
\begin{array}{c|l}
 n & a_0\\ \hline
 2 &(0,1,1,1),\ (1,1,1,1)\\
 3 &(1,1,1,1)\\
 4 &(1,1,1,2)\\
 5 &(1,1,2,2).
\end{array}
\end{equation}
Take \(n=1\) for \(\Z^4\). Let the vertex set be the \(x\in L_0\) with \(|nx_i|\le24q_i-1\) for all \(i\). In the difference box \(|nz_i|\le48q_i-2\), let \(\mathcal Z\) be the union of the forbidden sets \(q_iL_0\setminus U_{i-1}\) for \(1\le i\le4\). Join an affinely independent set \(E\) of at most five vertices as an edge whenever \(\conv E-\conv E\) meets \(\mathcal Z\).

\begin{theorem}\label{thm:finite}
The product bound for all four-dimensional bodies with \(q_4\le R\) is equivalent to the absence, in each of these finitely many hypergraphs, of an independent set containing zero of size \(q_1q_2sr+1\). An independent set contains no edge in full.
\end{theorem}

\begin{proof}
Suppose first that a counterexample exists. Among admissible independent quadruples \((v_i)\) with \(\beta_i v_i\in B\), choose one generating a sublattice \(S_1\) of minimum index \(n\). The cross-polytope on \(\pm\beta_i v_i\) lies in \(B\). Its volume is \(2^4\det(S_1)\prod_i\beta_i/4!\), as follows by dividing it into orthant simplices. Minkowski's second theorem \cite[Theorem~1.3]{alieh} gives \(\operatorname{vol}(B)\le 2^4\det(\Lambda)\prod_i\beta_i\). Thus \(n\le24\). In the coordinates \(x=\sum_i x_i v_i\), replacing the opposite pair \(\pm\beta_j v_j\) by \(\pm x\) for \(x\in B\) gives a cross-polytope still contained in \(B\). For \(x_j\ne0\) its volume changes by the determinant factor \(|x_j|/\beta_j\). Hence \(|nx_j|\le24\beta_j<24q_j\), also true when \(x_j=0\).

As in the rank-three argument of Section~\ref{sec:cutoffs}, every nonzero class modulo the frame lattice has centered coordinates of absolute sum greater than one, since a representative of sum at most one could replace the frame vector at its last nonzero coordinate and reduce the index. The closed unit cross-polytope thus has only zero and its vertices from the normalized lattice. The four-dimensional classification recorded by Mordell \cite[(4)]{mordell} gives the lattices in \eqref{eq:lattices}. In particular \(n\) annihilates the quotient, so \(nx_i\) is integral for lattice points. Related finite enumeration in frame coordinates appears in Goel's work on Ehrhart coefficients \cite{goel}. Translate \(K\) by one of its lattice points to contain zero. Its lattice points then lie in \(B\), so in the vertex box. Choose \(q_1q_2sr+1\) of them, including zero. Their hull \(P\) satisfies \((P-P)\cap q_iL_0\subset U_{i-1}\) by \eqref{eq:flag}. They form an independent set.

For the converse we verify that the edges detect every forbidden difference. Let \(A\) be a subset of vertices and \(z\in\mathcal Z\cap(\conv A-\conv A)\). Maximize \(t\ge0\) over nonnegative variables \(\alpha_a,\gamma_a,t\) subject to
\[
 \sum_{a\in A}\alpha_a(a,1,0)+
 \sum_{a\in A}\gamma_a(-a,0,1)+t(-z,0,0)=(0,1,1).
\]
Since \(z\ne0\), compactness of the difference hull gives a finite attained maximum \(t\ge1\). Choose a maximizing solution with the fewest positive coefficients. Its positive columns are linearly independent in \(\R^6\). A dependence with nonzero \(t\) component permits a small increase of \(t\), and one with zero \(t\) component permits moving to the first coefficient that becomes zero. Thus at most five positive coefficients are on vertices. The two supports \(E_+,E_-\) are disjoint. A common point would allow subtracting the smaller of its weights from both lists and renormalizing, strictly increasing \(t\). The common weight subtracted would be less than one since \(tz\ne0\).

Put \(E=E_+\cup E_-\). An affine dependence \(\sum_{a\in E}\xi_a a=0,\ \sum_{a\in E}\xi_a=0\) would give a dependence on the positive columns. Indeed, for \(d=\sum_{a\in E_+}\xi_a\), take changes
\[
 \delta\alpha_a=\xi_a-d\alpha_a\ (a\in E_+),\qquad
 \delta\gamma_a=-\xi_a-d\gamma_a\ (a\in E_-),\qquad
 \delta t=-dt.
\]
These changes satisfy the homogeneous constraints and are nonzero since \(t>0\) and \(\xi\ne0\). Therefore \(E\) is affinely independent. Its difference hull contains \(tz\) and zero, hence \(z\). This shows that \(E\) is an edge. Edge membership itself uses rational linear algebra: express \(z\) in the edge basis of the simplex, use the negative sum of the coefficients at the base vertex, and test whether the sum of the positive coefficients is at most one. This is equivalent to the coefficients being the difference of two probability vectors.

Now if \(A\) is independent and has the required size, \(P=\conv A\) avoids the forbidden differences in each \(q_iL_0\), since its difference hull lies in the difference box. Enlarge \(P\) to \(K_\varepsilon=P+\varepsilon[-1,1]^4\) for sufficiently small \(\varepsilon>0\). The difference body becomes \(P-P+2\varepsilon[-1,1]^4\). For \(0<\varepsilon\le1\), only finitely many forbidden points can lie in these enlargements, since they lie in a fixed compact set. Each has positive distance from \(P-P\), so the exclusion persists for small \(\varepsilon\). The rank of the lattice span at scale \(1/q_i\) is at most \(i-1\), so the reciprocal \(i\)-th minimum of the enlarged difference body is strictly less than \(q_i\), by attainment. The moduli of \(K_\varepsilon\) are therefore at most the prescribed ones. Its lattice points include \(A\), giving a counterexample with fourth modulus at most \(R\).
\end{proof}

At \((q_1,q_2,q_3,q_4)=(4,4,4,3)\), the only forbidden sets needed are \(4L_0\setminus\{0\}\) and \(3L_0\setminus U_3\). The box and these tests are invariant under signed permutations of the first three coordinates and sign change in the fourth. Up to these symmetries and replacement of a generator by a unit multiple modulo \(n\), the eight lattices are
\begin{equation}\label{eq:orbits}
\begin{array}{c|l}
 n & a_0\\ \hline
 1 &(0,0,0,0)\\
 2 &(1,1,1,0),\ (0,1,1,1),\ (1,1,1,1)\\
 3 &(1,1,1,1)\\
 4 &(1,1,2,1),\ (1,1,1,2)\\
 5 &(1,1,2,2).
\end{array}
\end{equation}
To obtain the rows, take absolute centered entries for each unit multiple of each permuted generator in \eqref{eq:lattices}, and sort the first three entries. The resulting lists of distinct vectors classify the orbits. Multiplication by two for \(n=5\) exchanges the centered absolute entries one and two, identifying the two fourth-coordinate choices. All eight size-\(193\) exclusions remain unevaluated. Even the index-one box has \(191^3\cdot143=996{,}405{,}553\) vertices before pruning.

\section*{Data and code availability}
This preprint presents a theoretical mathematical proof; no external empirical datasets were generated or analyzed.

\bibliographystyle{plain}
\begingroup
\raggedright
\bibliography{refs}

@article{alieh,
  author = {Aliev, Iskander and Henk, Martin},
  title = {{Minkowski}'s successive minima in convex and discrete geometry},
  journal = {Commun. Math.},
  volume = {31},
  number = {2},
  year = {2023},
  pages = {35--59},
  doi = {10.46298/cm.11155}
}

@article{averkov,
  author = {Averkov, Gennadiy},
  title = {A proof of {Lov\'asz}'s theorem on maximal lattice-free sets},
  journal = {Beitr. Algebra Geom.},
  volume = {54},
  number = {1},
  year = {2013},
  pages = {105--109},
  doi = {10.1007/s13366-012-0092-8}
}

@article{bhw,
  author = {Betke, Ulrich and Henk, Martin and Wills, J{\"o}rg M.},
  title = {Successive-minima-type inequalities},
  journal = {Discrete Comput. Geom.},
  volume = {9},
  year = {1993},
  pages = {165--175},
  doi = {10.1007/BF02189316}
}

@article{bhhl,
  author = {Bey, Christian and Henk, Martin and Henze, Matthias and Linke, Eva},
  title = {Notes on lattice points of zonotopes and lattice-face polytopes},
  journal = {Discrete Math.},
  volume = {311},
  number = {8--9},
  year = {2011},
  pages = {634--644},
  doi = {10.1016/j.disc.2011.01.006}
}

@misc{goel,
  author = {Goel, Dave},
  title = {Wills' (1981) conjecture holds if and only if the dimension is at most 4, and other miscellanea},
  year = {2026},
  doi = {10.5281/zenodo.23955454},
  note = {Zenodo preprint, \href{https://doi.org/10.5281/zenodo.23955454}{doi:10.5281/zenodo.23955454}}
}

@article{mal,
  author = {Malikiosis, Romanos-Diogenes},
  title = {A discrete analogue for {Minkowski}'s second theorem on successive minima},
  journal = {Adv. Geom.},
  volume = {12},
  number = {2},
  year = {2012},
  pages = {365--380},
  doi = {10.1515/advgeom-2012-0002}
}

@article{mordell,
  author = {Mordell, Louis J.},
  title = {Lattice octahedra},
  journal = {Canad. J. Math.},
  volume = {12},
  year = {1960},
  pages = {297--302},
  doi = {10.4153/CJM-1960-025-4}
}

@article{tointon,
  author = {Tointon, Matthew C. H.},
  title = {New bounds in the discrete analogue of {Minkowski}'s second theorem},
  journal = {Discrete Anal.},
  pages = {Paper No. 7, 6 pp.},
  year = {2024},
  doi = {10.19086/da.122972}
}

@misc{wangxue,
  author = {Wang, Jun and Xue, Fei},
  title = {Bounds for lattice points in terms of volume and successive minima},
  year = {2026},
  note = {arXiv:2610.41125}
}

@article{white,
  author = {White, G. K.},
  title = {Lattice tetrahedra},
  journal = {Canad. J. Math.},
  volume = {16},
  year = {1964},
  pages = {389--396},
  doi = {10.4153/CJM-1964-040-2}
}

@misc{xue,
  author = {Xue, Fei},
  title = {The discrete monotonicity property in rank two},
  year = {2026},
  note = {arXiv:2610.39026}
}
\endgroup
\end{document}